\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.09in,headheight=14pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Why a random election rarely has a dominating triple}]{hyperref}
\newtheoremstyle{result}{10pt}{8pt}{\normalfont}{}{\color{ink}\bfseries}{.}{.45em}%
{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}{Lemma}[section]

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Ga}{\overline\Phi}
\newcommand{\eps}{\varepsilon}
\newcommand{\cm}{c_*}
\newcommand{\hs}{h_*}
\newcommand{\ssx}{s_*}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Why a random election rarely has\\[3pt] a dominating triple\par}
\vspace{7pt}
{\small\textsc{Research note}\quad$\cdot$\quad 2 January 2027}
\end{center}
\begin{abstract}
A triple of candidates dominates if every outsider loses a head-to-head majority
vote to at least one of the three. Suppose $n$ voters rank $m$ candidates
independently and uniformly, with $m\to\infty$ and $n/m^4\to\infty$.
The expected number of dominating triples grows like
$\sqrt{2\pi}\,m\sqrt{\log m}$, yet the probability that even one exists is
$m^{-7/9+o(1)}$. Nearly the entire mean comes from triples containing
a Condorcet winner. For each fixed committee size we determine the leading constant in
the mean and the exponent of the existence probability. The minimum size
of a dominating committee is asymptotic in probability to
$0.78745\ldots\sqrt{\log m}$. We locate it to within a bounded additive
error and give a polynomial-time algorithm attaining this accuracy
with high probability.
\end{abstract}

\section{Can three candidates cover the field?}\label{intro}
Once the ballots have been counted, choose three candidates. For each
outsider you may decide which of the three will face that outsider in a
head-to-head vote. Can you choose the triple so that you always win?

Write $i\succ j$ if strictly more than half of the voters rank $i$ above $j$.
A committee $S$ \emph{dominates} if for every $j\notin S$ some $i\in S$
satisfies $i\succ j$. An outsider who loses to no member of $S$ is a
\emph{blocker}. A tie leaves the outsider unbeaten in that comparison.
Let $N_k$ count the dominating committees of size $k$, and let $D$ be the
smallest such size.

Throughout, each of $n$ voters independently chooses a uniform permutation
of the $m$ candidates. We assume $m\to\infty$ and $n/m^4\to\infty$.
The number of voters may be even or odd. All logarithms are natural.
An event holds \emph{with high probability} if its probability tends to one.

In a November 2026 seminar abstract, Pittel \cite{talk} announced a lower
bound of order $m\sqrt{\log m}$ for $\E N_3$ and conjectured that the
typical number of dominating triples is at least of this order. We use the pairwise
condition stated there, as discussed on page~\pageref{definitions}.

\begin{theorem}[Dominating triples]\label{main}
The probability of finding a dominating triple tends to zero even as the expected number of such triples tends to infinity. More precisely,
\[
 \boxed{\displaystyle \Pr(N_3>0)=m^{-7/9+o(1)}}\qquad
 \boxed{\displaystyle \E N_3\sim\sqrt{2\pi}\,m\sqrt{\log m}} .
\]
For every fixed $\eps>0$, with high probability \emph{every} triple has
at least $m^{1/4-\eps}$ outsiders who strictly beat all three members.
\end{theorem}

This disproves the pairwise conjecture. To see how a large mean is possible,
consider an election in which one candidate beats everyone else.
This candidate, the \emph{Condorcet winner}, belongs to
$\binom{m-1}{2}$ dominating triples. We will see that such elections
explain almost the entire mean.

\newpage
\subsection*{From triples to arbitrary committees}

Theorem~\ref{main} raises three questions. How does the exponent $7/9$
depend on the committee size? How much does a single winner contribute to
the average? And if three candidates rarely suffice, how many do we need?

\begin{theorem}[Existence for fixed $k$]\label{prob}
For each fixed integer $k\ge2$,
\[
 \Pr(D\le k)=\Pr(N_k>0)=m^{-\rho_k+o(1)},\qquad
 \rho_k=\left(1+\frac{1}{1+\sqrt{k+1}}\right)^2-1 .
\]
\end{theorem}

The equality of events follows because adding members preserves domination.
For $k=3$ the quantity in parentheses is $4/3$, giving
$\rho_3=(4/3)^2-1=7/9$. Section~\ref{rare} explains why a single
exceptionally strong member determines this exponent.

\begin{theorem}[The contribution of a single winner]\label{expect}
Let $W$ be the event that the election has a Condorcet winner.
For each fixed integer $k\ge2$,
\[
 \E N_k\sim\binom{m-1}{k-1}\Pr(W)
 \sim\frac{\sqrt{8\pi}}{(k-1)!}\,m^{k-2}\sqrt{\log m}.
\]
Yet among elections with a dominating triple, the fraction with a
Condorcet winner satisfies $\Pr(W\mid N_3>0)=m^{-2/9+o(1)}$.
\end{theorem}

There are two ways to sample. If we give each election with a dominating
triple equal weight, almost none of these elections have a Condorcet winner. If we list all
pairs consisting of an election and one of its dominating triples and
sample a pair uniformly, almost every chosen triple contains that winner.

\begin{theorem}[The minimum committee size]\label{sharp}
Put $L=\sqrt{2\log m}$, let $\Phi$ be the standard normal distribution
function and define
\[
 h(s)=-\log\Phi(-s),\qquad
 \cm=\max_{s\ge0}\frac{s}{h(s)},\qquad
 \hs=h(\ssx),
\]
where $\ssx$ is the unique maximizer. For an absolute constant $M$,
with high probability
\[
 \boxed{\displaystyle |D-K|\le M,\qquad K=\cm L+\frac{\log L}{2\hs}.}
\]
A polynomial-time algorithm using Borda scores and pairwise vote counts
returns a dominating committee of size at most $D+O(1)$ with high probability.
\end{theorem}

With $\cm=0.556814313\ldots$ and $1/(2\hs)=0.209219227\ldots$, we obtain
\[
 \frac{D}{\sqrt{\log m}}\ \longrightarrow\ 0.78745435\ldots
 \quad\text{in probability}.
\]
The term involving $\log L$ is needed for bounded additive error.
Theorem~\ref{prob} concerns fixed $k$, so substituting a growing $k$
into its formula would not justify Theorem~\ref{sharp}.

\subsection*{Two meanings of a winning committee}\label{definitions}
Must a majority agree on \emph{which} member beats a given outsider? Elkind, Lang and Saffidine \cite[pp.~497--498]{els} distinguish
the two conditions below. Each must hold for every outsider $x$.

\begin{itemize}
\setlength{\itemsep}{2pt}
\item In a \emph{dominating set}, at least one member defeats $x$ by a majority.
\item In a \emph{Condorcet winning set}, a majority of voters each rank
some member above $x$. These voters may favor different members.
\end{itemize}

For example, consider the three ballots, listed from best to worst,
\[
  a\,x\,b\,c,\qquad b\,x\,c\,a,\qquad c\,x\,a\,b .
\]
Every voter prefers a member of $\{a,b,c\}$ to $x$. But $x$ beats each of
$a,b,c$ by two votes to one. Thus this triple is a Condorcet winning set
and $x$ is a blocker in the pairwise sense.

Under the second definition, \emph{all} triples win with high probability
in our regime. Indeed, a random voter ranks at least one member of a fixed
triple above a fixed outsider with probability $3/4$, since
only one of the four possible top choices is the outsider.
Hoeffding's inequality and a union bound give
\[
 \Pr(\text{some triple fails the second condition})
 \le \binom m3(m-3)e^{-n/8}=o(1).
\]
Our negative answer concerns the pairwise formulation in \cite{talk}.

\paragraph{Related work.}
Lin, Qin, Wang and Xia \cite[Theorem 1.2]{lin} proved that fixed-size
majority-dominating committees disappear as $m$ grows for a sufficiently
large \emph{fixed} number of voters. Their order of limits leaves open
the regime considered here, in which the electorate grows much faster
than the candidate set. For the one-candidate problem, Section~\ref{mean}
relates our estimates to the classical probability of a Condorcet winner.

\subsection*{Guide to the proofs}
The key calculation asks how likely a \emph{single} outsider is to beat
all the members of a given committee. It gives a short proof of the
negative answer before we need to analyze the rare elections that
do have a dominating triple.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llr@{}}
\toprule
Question & Argument & Page\\
\midrule
Why does every triple usually fail? & One outsider beats all three & \pageref{short}\\
Where does $7/9$ come from? & One exceptional member & \pageref{rare}\\
Why is the mean so large? & A single winner & \pageref{mean}\\
Why does $D$ grow like $\sqrt{\log m}$? & The most likely blockers & \pageref{size}\\
How do we find a small committee? & Borda scores and two searches & \pageref{upper}\\
Why can we not do much better? & Counting the remaining blockers & \pageref{lower}\\
\bottomrule
\end{tabular}
\end{center}

The first three arguments prove Theorems~\ref{main}--\ref{expect}.
The last three prove Theorem~\ref{sharp}. Appendix~\ref{normalproof}
gives the error bounds for the normal approximation, including the case
of a growing committee.

\section{Why every triple usually fails}\label{short}

Fix a triple $S$. We want to find an outsider who beats all three
members. The three contests are dependent because the same outsider
takes part in each. Our first step separates what the outsider brings
to all three contests from what is specific to each opponent.

\subsection*{Represent each ballot by independent numbers}

For voter $v$ and candidate $i$, generate $U_{vi}$ uniformly on $[0,1]$,
independently over all $v,i$. The voter ranks candidates in decreasing
order of these numbers. Symmetry gives every permutation the same
probability. The column $U_{\cdot i}$ contains all the draws for
candidate $i$. Associate to this column the score
\[
 X_i=\sqrt{\frac{12}{n}}\sum_{v=1}^n(U_{vi}-1/2).
\]
Since a uniform variable has variance $1/12$, the scores have variance
one. They are independent across candidates. They are auxiliary random
variables for the proof. Section~\ref{upper} shows how to use observed
rankings in the algorithm.

Write $\phi$ and $\Phi$ for the standard normal density and distribution
function, and $\Ga=1-\Phi$. The ordinary Berry--Esseen inequality gives
\begin{equation}\label{scalar}
 \sup_{x\in\R}|\Pr(X_i\le x)-\Phi(x)|=O(n^{-1/2})=o(m^{-2}).
\end{equation}
This small absolute error lets us estimate even the upper end of the
score distribution. Recall $L=\sqrt{2\log m}$. Since
$\phi(L)=1/(m\sqrt{2\pi})$ and $\Ga(L)\le\phi(L)/L$,
\begin{equation}\label{max}
 \Pr\bigl(\max_{i\le m}X_i>L\bigr)
 \le m\Ga(L)+O(m/\sqrt n)=o(1).
\end{equation}

\subsection*{Reveal only the committee}

Fix any $k$ labels forming a set $S$, and reveal their columns.
For a fresh outsider $j$ the chance that voter $v$ ranks $j$ above $i$
is $1-U_{vi}$. Subtract these conditional means from the indicators
of the individual votes and put
\[
 Y_i=\sqrt{\frac{12}{n}}\sum_{v=1}^n
 \bigl(\ind_{\{U_{vj}>U_{vi}\}}-(1-U_{vi})\bigr),\qquad i\in S .
\]
If $V_{ji}$ is the number of votes for $j$ over $i$, then
\[
 \sqrt{12/n}\,(V_{ji}-n/2)=Y_i-X_i .
\]
Thus $j$ blocks $S$ precisely when $Y_i\ge X_i$ for every $i\in S$.
All the inequalities are strict exactly when $j$ defeats every member outright.

There are two kinds of dependence to keep separate. For a single
outsider the $Y_i$ are correlated. For \emph{different} outsiders the
vectors of comparisons are conditionally independent, since they are
functions of different fresh columns. In particular, if the conditional
probability that a fresh outsider blocks is $p$, then
\begin{equation}\label{binomial}
 \Pr(S\text{ dominates}\mid U_{\cdot i},\,i\in S)=(1-p)^{m-k}.
\end{equation}

\subsection*{A one-dimensional integral for a single outsider}

There is a useful normal approximation to the $k$ comparisons. In that
approximation, the outsider has a score $Z$ and each comparison has
an additional fluctuation $G_i$, with $Z$ and all the $G_i$ independent
standard normals. The model for $Y_i$ is $Z+G_i$. Once we know $Z=z$,
the probability of reaching the threshold $X_i$ is $\Phi(z-X_i)$.
We can therefore multiply these probabilities and average over $z$.

The following lemma makes this calculation precise. A set is called
\emph{regular} if the conditional covariances of the $Y_i$ are within
$m^{-3/2}$ of $2$ on the diagonal and $1$ off the diagonal.
This condition can be checked using only the columns in $S$. The
appendix proves both that, for an absolute $c>0$,
\begin{equation}\label{regular}
 \Pr(\text{some set is irregular})\le 2m^2 e^{-c n/m^3},
\end{equation}
and that regularity suffices for the approximation. The bound
in \eqref{regular} is smaller than every inverse power of $m$.

\begin{lemma}[One outsider]\label{normal}
Fix the columns of a regular committee $S$ of size $k\le2L$. The
probability that one fresh outsider blocks $S$ differs by at most
$m^{-7/5}$, for all sufficiently large $m$, from
\begin{equation}\label{q}
 q(X_S)=\int_{\R}\phi(z)\prod_{i\in S}\Phi(z-X_i)\dd z .
\end{equation}
The same error bound holds for strict comparisons. To require that
the outsider lose to a particular member $i$, replace its factor by
$\Phi(X_i-z)$. To require that the outsider's score $X_j$ lie in an
interval, restrict the integral to that interval. These modifications
may be combined.
\end{lemma}

The exponent $7/5$ is convenient because even after summing over
$m-k$ outsiders the error is at most $m^{-2/5}$. Only the probability
for one fresh column has been approximated. Independence across
outsiders is exact once the committee columns have been fixed.

\subsection*{Why look for an outsider with score \(3L/4\)?}

Suppose the three scores are all at most $L$. Raising all three to $L$
can only make the Gaussian integral smaller. In this more demanding
case, how high a score should we look for in an outsider?

At a score $z=xL$ with $0<x<1$ the normal density is proportional to
$m^{-x^2}$. The chance of making up the remaining gap $(1-x)L$
against one opponent is $m^{-(1-x)^2+o(1)}$ by the normal tail estimate
$\Ga(y)\sim\phi(y)/y$ as $y\to\infty$.
There are three gaps to make up. Combining the four exponents gives
\[
 x^2+3(1-x)^2=\frac34+4\left(x-\frac34\right)^2 .
\]
The most favorable balance is at $x=3/4$. We now turn this calculation
into a bound that holds for all triples at once.

\begin{proof}[Proof that every triple has many blockers]
Fix a regular triple with member scores at most $L$. In \eqref{q} keep
only $3L/4\le z\le3L/4+1/L$. Throughout this interval the density is
at least its value at the right endpoint, and every comparison factor
is at least $\Ga(L/4)$. Lemma~\ref{normal} gives
\begin{align*}
 \Pr(j\text{ strictly beats all of }S\mid\text{columns of }S)
 &\ge \frac1L\,\phi(3L/4+1/L)\,\Ga(L/4)^3-m^{-7/5}\\
 &=m^{-9/16-3/16+o(1)}=m^{-3/4+o(1)} .
\end{align*}
Here the density contributes $9/16$ to the exponent and the three
normal tails contribute $1/16$ each. The bound is uniform over the
columns under consideration.

Let $H_S$ count the outsiders who strictly beat all three members.
Conditionally, $H_S$ is binomial with mean $\mu\ge m^{1/4-o(1)}$.
For any fixed $\eps>0$, eventually $m^{1/4-\eps}\le\mu/2$, and the
Chernoff bound gives
\[
 \Pr(H_S<m^{1/4-\eps}\mid\text{columns of }S)
 \le e^{-\mu/8}\le \exp(-m^{1/4-o(1)}).
\]
For each fixed triple, integrate this estimate over its own regular
columns with scores at most $L$. Then sum over all triples. The total
failure probability is at most
\[
 \Pr(\max_i X_i>L)+\Pr(\text{some set is irregular})
       +\binom m3\exp(-m^{1/4-o(1)})=o(1)
\]
by \eqref{max} and \eqref{regular}.
\end{proof}

This proves the negative answer to the pairwise conjecture. Notice
the order of the argument. We tested the columns of a fixed
committee before exposing any outsiders. Conditioning at the outset
on \emph{all} scores being at most $L$ would have changed the distribution
of the fresh column in Lemma~\ref{normal}. The same distinction will
matter when we actively search for strong candidates.

\section{How rare is a dominating triple?}\label{rare}

Suppose we can choose two candidates with scores close to $L$. How high
must the third score be to give the triple a good chance of dominating?
We will see that the critical value is $4L/3$. Finding one candidate at
this height among $m$ costs a factor of about
\[
 m\cdot m^{-(4/3)^2}=m^{-7/9}.
\]
The main point is to show that looking for several moderately strong
candidates cannot improve this exponent. We first estimate the chance of
beating a \emph{given} committee. Then we account for the freedom to
choose its members.

\subsection*{How hard is it for one outsider to block the committee?}

Fix $k\ge2$ and measure the scores of the $k$ members in units of
$L=\sqrt{2\log m}$, writing $a_i=X_i/L$. Recall from \eqref{q} that in
the Gaussian approximation an outsider with score $Lx$ blocks the
committee with probability $\prod_i\Phi(L(x-a_i))$. A member with
$a_i>x$ contributes a factor $m^{-(a_i-x)^2+o(1)}$. If $a_i\le x$,
the factor is at least $1/2$. The density of the outsider's own score
contributes a further factor proportional to $m^{-x^2}$.

We therefore minimize the sum of these exponents. Put $y_+=\max(y,0)$ and
\[
 f_a(x)=x^2+\sum_{i=1}^k(a_i-x)_+^2,\qquad
 F(a)=\min_{x\ge0}f_a(x).
\]
Negative $x$ cannot improve on $x=0$. We claim that, uniformly for $a$
in any fixed compact set,
\begin{equation}\label{rate}
 q(La)=m^{-F(a)+o(1)}.
\end{equation}
Indeed, substitute $z=Lx$ in \eqref{q} and use
$\Ga(y)\le e^{-y^2/2}$ for $y\ge0$. If $x_0$ minimizes $f_a$, the
convexity of $f_a(x)-x^2$ and $f_a'(x_0)=0$ give
$f_a(x)\ge F(a)+(x-x_0)^2$. Hence
\[
 q(La)\le\frac{L}{\sqrt{2\pi}}\int_{\R}m^{-f_a(x)}\dd x
 \le m^{-F(a)}.
\]
For a lower bound integrate over $[x_0,x_0+1/L]$. The comparison
factors are increasing there, so we may evaluate them at $x_0$ and the
density at the right endpoint. Since $0\le x_0\le\max_i(a_i)_+$,
the density changes by a factor of at most $e^{O(L)}$.
The bound $\Ga(y)\ge c(1+y)^{-1}e^{-y^2/2}$ for $y\ge0$ now gives
$q(La)\ge c'(1+L)^{-k}e^{-O(L)}m^{-F(a)}$, proving \eqref{rate}.
The bound on $x_0$ also shows that $F$ is continuous, since on any bounded
range of scores we can minimize over a common compact interval.

\paragraph{Why the critical exponent is one.}
There are $m-k$ outsiders. Given the columns of a regular committee,
each blocks it independently with probability $q(La)+O(m^{-7/5})$ by
Lemma~\ref{normal}. For bounded $a$ and fixed $\delta>0$ this gives
\begin{align*}
 F(a)\le 1-\delta
 &\quad\Longrightarrow\quad
 \Pr(S\text{ dominates}\mid\text{columns of }S)
 \le \exp(-m^{\delta/2}),\\
 F(a)\ge 1+\delta
 &\quad\Longrightarrow\quad
 \Pr(S\text{ has a blocker}\mid\text{columns of }S)=o(1).
\end{align*}
For the first line use $(1-p)^{m-k}\le e^{-(m-k)p}$, and for the
second use the union bound. We can also apply the first line with any
coordinatewise upper bounds on the scores, or the second with lower
bounds, since $q$ decreases in each score.

\subsection*{One exceptional member}

Try scores $(1+d,1,1)$ for a triple, where $0\le d<1$. The minimum
of $x^2+(1+d-x)^2+2(1-x)^2$ occurs at $x=(3+d)/4$. This is below $1$,
so all three comparison terms are active and we have found the minimum
of $f_a$ as well. Thus
\[
 F(1+d,1,1)=\frac{3+2d+3d^2}{4}.
\]
Setting this equal to $1$ gives $d=1/3$, as promised. For a $k$-set
the same calculation gives
\begin{equation}\label{criticalfixed}
 x_0=\frac{k+d}{k+1},\qquad
 F(1+d,1,\ldots,1)=\frac{k+2d+kd^2}{k+1}.
\end{equation}
This expression first reaches $1$ at $1+d=b_k=1+1/(1+\sqrt{k+1})$.
We next show why the corresponding exponent $\rho_k=b_k^2-1$
is optimal.

\subsection*{What can we gain by searching among all candidates?}

For a specified candidate, the following bound holds even far into the tail.
\begin{equation}\label{scoretailfixed}
 \Pr(X_i\ge yL)\le m^{-y^2}\qquad(y\ge0).
\end{equation}
Indeed the moment generating function of $X_i$ at $t$ is
$(\sinh u/u)^n$ with $u=t\sqrt{3/n}$. Since $(2j+1)!\ge 6^j j!$ for $j\ge0$
by induction, comparing power series gives $\sinh u/u\le e^{u^2/6}$.
Hence $\E e^{tX_i}\le e^{t^2/2}$. Taking
$t=yL$ gives \eqref{scoretailfixed}.

For any fixed set $T$ of $j$ candidates and any fixed $v>0$ we deduce
\begin{equation}\label{fixed}
 \Pr\left(\sum_{i\in T}(X_i/L)_+^2\ge v\right)\le m^{-v+o(1)}.
\end{equation}
To see this, put $H_i=(X_i)_+^2/2$. Then $\Pr(H_i>s)\le e^{-s}$
for $s\ge0$, so $\E e^{tH_i}\le (1-t)^{-1}$ for $0<t<1$.
By independence the probability that $\sum_{i\in T}H_i\ge v\log m$
is at most $(1-t)^{-j}m^{-tv}$. Choose $t=1-1/\log m$.

Now allow the committee to be chosen after seeing all the scores. For
each score $a_i>1$ we have up to $m$ choices of label, saving one unit
in the exponent $a_i^2$. This suggests measuring the excess by
\[
 R(a)=\sum_{i=1}^k\bigl(\max(1,a_i)^2-1\bigr).
\]
If $R(a)\ge r>0$, the $j$ members with $a_i>1$ have squared scores
summing to at least $j+r$. Apply \eqref{fixed} to these $j$ labels and
sum over the choices. For fixed $r>0$ we get
\begin{equation}\label{excess}
 \Pr\bigl(\exists\,S,\ |S|=k,\ R(X_S/L)\ge r\bigr)
 \le\sum_{j=1}^k m^j m^{-(j+r)+o(1)}=m^{-r+o(1)}.
\end{equation}

\paragraph{Why one exceptional member suffices.}
First raise all $a_i<1$ to $1$, which can only increase $F$.
For each fixed $x\ge0$ the function $g(u)=(\sqrt u-x)_+^2$ is convex
on $u\ge1$, since its derivative $(1-x/\sqrt u)_+$ is nondecreasing.
Thus for $s,t\ge0$,
\[
 g(1+s)+g(1+t)\le g(1+s+t)+g(1).
\]
Applying this repeatedly puts all the excess in a single squared score.
The resulting inequality holds for every $x$, so it survives minimization,
giving
\begin{equation}\label{concentrate}
 F(a)\le F\bigl(\sqrt{1+R(a)},1,\ldots,1\bigr).
\end{equation}

We can now prove the upper bound in Theorem~\ref{prob}. Fix a small
$\eta>0$. If $R(a)\le\rho_k-\eta$, the scores raised to at least $1$
are bounded, and \eqref{concentrate} and \eqref{criticalfixed} put
their $F$ below $1$ by some fixed $\delta>0$. Even after summing over
$m^k$ possible committees, their probability of dominating is at most
$m^k\exp(-m^{\delta/2})$ on regular selections. Adding the probabilities
in \eqref{regular} and \eqref{excess} gives
\[
 \Pr(N_k>0)\le m^{-\rho_k+\eta+o(1)}.
\]

\subsection*{Finding a committee that dominates}

For the reverse bound, choose $\eta>0$ so small that $b_k+\eta<\sqrt2$.
Split the labels into $k$ groups of nearly equal size. In each group
scan the labels in order and stop at the first score meeting the
threshold. Use $(b_k+\eta)L$ in the first group and $L$ in all others.

For either threshold $yL$, the scalar Berry--Esseen error $o(m^{-2})$
is negligible compared with the normal tail because $y^2<2$. Thus
\[
 p_y:=\Pr(X_i\ge yL)\sim \frac{m^{-y^2}}{yL\sqrt{2\pi}}.
\]
In a group of size $g\sim m/k$, we have $gp_y=o(1)$, so the probability
of finding a member is $1-(1-p_y)^g\sim gp_y$. The groups are independent.
Each of the last $k-1$ groups succeeds with probability of order $1/L$.
Consequently all $k$ searches succeed with probability
\[
 m^{-((b_k+\eta)^2-1)+o(1)}.
\]
By \eqref{regular}, requiring the selected committee to be regular leaves
this estimate unchanged.

\paragraph{What has the search revealed about the outsiders?}
Condition on the selected labels and their columns. A label later than
the selected one in its group is untouched. For an earlier label $j$,
the only information is $X_j<yL$ for that group's threshold. Independence
of the columns therefore bounds its conditional probability of blocking
by the probability for a fresh outsider divided by $1-p_y$, a factor of
at most two. This argument uses regularity only of the selected columns.

By \eqref{criticalfixed}, $F(b_k+\eta,1,\ldots,1)>1$. Hence the chance
that a fresh outsider blocks is $o(1/m)$ uniformly for these regular
selections. Summing over the remaining labels proves that the selected
committee dominates with conditional probability $1-o(1)$. In particular
\[
 m^{-((b_k+\eta)^2-1)+o(1)}
 \le \Pr(N_k>0) \le m^{-\rho_k+\eta+o(1)} .
\]
Take logarithms, divide by $\log m$ and let $m$ tend to infinity before
letting $\eta$ decrease to zero. Both exponents approach $-\rho_k$.
This proves Theorem~\ref{prob} and, for $k=3$, the probability formula
in Theorem~\ref{main}.

\section{Why the mean grows even as the probability falls}\label{mean}

A Condorcet winner can be joined by \emph{any} two other candidates to
make a dominating triple. Thus a single election with such a winner
contributes at least $\binom{m-1}{2}$ triples. We will show that these
triples account for asymptotically the entire mean, even though most
elections that admit a dominating triple have no Condorcet winner.

\subsection*{The probability of a Condorcet winner}

Write $W$ for the event that there is a Condorcet winner and $p_m$ for
the probability that a specified candidate beats every opponent. We give
the calculation for our simultaneous limit. The infinite-electorate
asymptotic goes back to May \cite{may,hazla}. See also Pittel
\cite{pittel} and Schubr \cite{schubr}.

Given one regular column of score $X$, its chance of beating a fresh
opponent is $\Phi(X/\sqrt2)+O(m^{-7/5})$ by Lemma~\ref{normal}, since
$Z+G_1$ has variance two. The $m-1$ opponents are conditionally independent.
For $X\ge0$ the base is at least $1/2$ before the error is added, so
raising it to the power $m-1$ incurs only a relative error $o(1)$.
For $X<0$ the chance of beating everyone is exponentially small.
The function $\Phi(x/\sqrt2)^{m-1}$ increases from zero to one, so
the scalar Berry--Esseen bound changes its expectation by at most
$O(1/\sqrt n)$ when $X$ is replaced by a standard normal. Including
the negligible irregular columns gives
\[
 p_m=(1+o(1))\int_{\R}\phi(x)\Phi(x/\sqrt2)^{m-1}\dd x+o(m^{-2}).
\]

Set $u=\Ga(x/\sqrt2)$. The integral becomes
$\int_0^1(1-u)^{m-1}g(u)\dd u$, where Mills' ratio gives
\[
 g(u)=\sqrt2\,e^{-[\Phi^{-1}(1-u)]^2/2}
 \sim 2\sqrt{2\pi}\,u\sqrt{\log(1/u)}\qquad(u\downarrow0).
\]
Indeed, for $z=\Phi^{-1}(1-u)$ we have $\phi(z)\sim uz$ and
$z\sim\sqrt{2\log(1/u)}$. Now substitute $v=mu$. After multiplication
by $m^2/\sqrt{\log m}$ the integrand tends to
$2\sqrt{2\pi}\,ve^{-v}$. It is bounded on $0<v<m$ by
$Cve^{-v/2}\sqrt{1+|\log v|}$, using
$g(u)\le C u\sqrt{1+\log(1/u)}$. Dominated convergence and uniqueness
of a strict winner give
\begin{equation}\label{winner}
 p_m\sim\frac{\sqrt{8\pi\log m}}{m^2},\qquad \Pr(W)=mp_m .
\end{equation}

\subsection*{Can a committee share the work?}

Fix a particular $k$-set $S$. We will show that the event in which
$S$ dominates while \emph{no single member beats every outsider} has probability
$o(m^{-2})$. Focusing on outsiders lets us leave all comparisons
within $S$ until the end.

Write $a_i=X_i/L$, $v_i=(a_i)_+$ and $r=\|v\|_2$. Taking $x=r/2$ in
the definition of $F$ gives
\[
 F(a)=F(v)\le r^2/4+\sum_i(v_i-r/2)_+^2\le r^2/2 .
\]
Indeed $(v_i-r/2)_+\le v_i/2$, strictly if $0<v_i<r$.
On the nonnegative ball $r^2\le2$, the only points where $F(v)$
can reach $1$ are therefore the vectors $\sqrt2\,e_i$.

Thus we encounter a different critical score. The search for \emph{some}
dominating triple could use two members near $L$ and one near $4L/3$.
For a committee \emph{fixed in advance}, the configurations that matter
for the mean instead have one member near $\sqrt2\,L$ and all the
other positive scores small compared with $L$.

This identifies the only score configurations that need closer
attention. The values $1.4$ and $0.05$ below simply leave enough
room in the tail bounds. Around each such point take the neighborhood
$v_i>1.4$ and $v_\ell<0.05$ for every $\ell\ne i$.
Outside these neighborhoods, continuity and compactness give
$F(v)\le1-\delta$ on $r^2\le2+\eta$ for some $\delta,\eta>0$.
Otherwise a sequence with $r^2\le2+o(1)$ and $F(v)\to1$ would have
a limit point outside the neighborhoods with $F(v)=1$.
The event $r^2>2+\eta$ already has probability $o(m^{-2})$ by
\eqref{fixed}. On the remaining part of the complement use the
larger thresholds $Lv$ in \eqref{rate}. As in Section~\ref{rare},
the chance of domination is at most $\exp(-m^{\delta/2})$ for regular
columns.

It remains to consider a committee with one very strong member $i$.
If $i$ fails to beat an outsider but $S$ dominates, some other member
$\ell$ must beat that same outsider. In our neighborhood this requires
\[
 Y_i\ge X_i>1.4L,\qquad Y_\ell<X_\ell<0.05L.
\]
In particular $Y_i-Y_\ell/2>1.375L$. The corresponding Gaussian
difference has variance $2+2/4-1=3/2$. By Lemma~\ref{normal} applied
to the two comparisons, the conditional probability for a given
outsider and $\ell$ is at most
\[
 \Ga\left(\frac{1.375L}{\sqrt{3/2}}\right)+m^{-7/5}
 \le m^{-1.26+o(1)} .
\]
This bound holds uniformly on regular columns in the neighborhood.
The probability that the scores fall in this neighborhood is at most
$\Pr(X_i>1.4L)\le m^{-1.96}$ by \eqref{scoretailfixed}.
Summing over $i,\ell$ and the outsider thus costs at most
$k(k-1)m\cdot m^{-1.96}m^{-1.26+o(1)}=o(m^{-2})$, as claimed.

\paragraph{From a fixed committee to the mean.}
A specified member of $S$ beats all outsiders with probability
$p_{m-k+1}$, since restricting the ballots to that member and the
outsiders preserves independent uniform rankings. On the other hand,
if $S$ contains the unique overall winner it certainly dominates. Hence
\[
 k p_m\le\Pr(S\text{ dominates})\le k p_{m-k+1}+o(m^{-2})
 \sim k p_m .
\]
Multiplying by $\binom mk$ gives
$\E N_k\sim\binom{m-1}{k-1}\Pr(W)$, proving the mean estimate in
Theorem~\ref{expect}. In particular the mean number of triples is
asymptotic to $\sqrt{2\pi}\,m\sqrt{\log m}$.

Finally, every election with a winner admits a dominating triple.
By \eqref{winner} and Theorem~\ref{prob},
\[
 \Pr(W\mid N_3>0)=\frac{\Pr(W)}{\Pr(N_3>0)}
 =m^{-2/9+o(1)}\longrightarrow0 .
\]
If we give each election with a dominating triple equal weight, almost
none have a winner. If we give each dominating triple across those
elections equal weight, almost all contain a winner. The difference
comes from the $\binom{m-1}{2}$ triples contributed by each winner. This completes the proofs of Theorems~\ref{expect}
and~\ref{main}.

\section{How many candidates are enough?}\label{size}

Every fixed committee size eventually fails with high probability. What
changes when we allow the size to grow? We will first locate $D$ up to
a factor of $1+o(1)$. This shorter argument explains the leading constant
in Theorem~\ref{sharp}. We then examine the same integral more closely
to obtain a bounded additive error.

\subsection*{Where the constant comes from}

Imagine a committee whose $k$ members all have score $L=\sqrt{2\log m}$.
In the Gaussian integral \eqref{q} write the outsider's score as $z=L-s$.
Since $m\phi(L-s)=e^{Ls-s^2/2}/\sqrt{2\pi}$, we obtain
\begin{equation}\label{basic}
 m q(L,\ldots,L)=\frac{1}{\sqrt{2\pi}}\int_\R
  \exp\{Ls-s^2/2-kh(s)\}\dd s,\qquad h(s)=-\log\Phi(-s).
\end{equation}
For fixed $s>0$, the expected number of outsiders per unit score at
$L-s$ grows like $e^{Ls}$ up to a constant factor. Each outsider has to pass $k$ comparisons,
contributing a factor $\Phi(-s)^k=e^{-kh(s)}$. To make the product small
at \emph{every} such score, we need $k/L$ to exceed $s/h(s)$ for all $s>0$.
This explains the maximization in Theorem~\ref{sharp}.

The maximum is attained at a unique $\ssx>0$. Indeed,
\[
 h'(s)=\frac{\phi(s)}{\Ga(s)},\qquad h''(s)=h'(s)\bigl(h'(s)-s\bigr)>0 .
\]
For $s>0$ use $\Ga(s)<\phi(s)/s$, and for $s\le0$ use $h'(s)>0$.
The ratio $s/h(s)$ vanishes at zero and tends to zero as $s\to\infty$.
Its derivative has the sign of $h(s)-sh'(s)$, which decreases strictly
for $s>0$. At the unique maximizer,
\begin{equation}\label{stationary}
 \cm=\frac{\ssx}{\hs},\qquad \hs=h(\ssx),\qquad \cm h'(\ssx)=1.
\end{equation}
Solving $h(s)=sh'(s)$ numerically gives $\ssx=1.3306958\ldots$,
$\hs=2.3898377\ldots$ and $\cm=0.5568143\ldots$.

\subsection*{A short proof that \(D/L\) tends to \(\cm\)}

\paragraph{Below the threshold.}
Take $k=\lfloor bL\rfloor$ with $0<b<\cm$ fixed.
On a fixed interval around $\ssx$ we have $s-bh(s)\ge\delta>0$.
Therefore the integral in \eqref{basic} is at least $\exp(cL)$ for
some $c>0$ and all large $m$. Raising all scores to $L$ decreases
the blocking probability, so this gives a lower bound for any committee
whose scores are at most $L$.

For a fixed regular committee satisfying this score bound, the conditional
mean number of blockers is at least $\exp(c'L)$ for some $c'>0$.
Here replacing $m$ by $m-k$ changes the estimate by a factor $1-o(1)$,
and Lemma~\ref{normal} costs only $O(m^{-2/5})$ in the mean.
By \eqref{binomial} the probability of no blocker is at most
$\exp(-\exp(c'L))$. There are at most $m^k=\exp(O(L^3))$ possible
committees. Thus a union bound, together with \eqref{max} and
\eqref{regular}, proves $\Pr(D\le k)=o(1)$.

\paragraph{Above the threshold.}
It suffices to take $\cm<b<1$ and $k=\lceil bL\rceil$.
We need $k$ candidates whose scores come close to $L$. Lower the score
threshold to $t=L-3\log L/L$. By \eqref{scalar} and Mills' ratio,
\[
 m\Pr(X_i\ge t)\sim\frac{m\phi(t)}{t}
 \sim\frac{L^2}{\sqrt{2\pi}} .
\]
The number above threshold is binomial, so there are at least $k$ with
high probability. Take the first $k$ in label order.

For equal member scores $t$, the substitution $z=t-s$ in \eqref{q} gives
\begin{equation}\label{shift}
 m q(t,\ldots,t)=\frac{e^{(L^2-t^2)/2}}{\sqrt{2\pi}}
 \int_\R \exp\{ts-s^2/2-kh(s)\}\dd s .
\end{equation}
The function $s-bh(s)$ is strictly negative on $\R$ and tends to
$-\infty$ at both ends. Its supremum remains bounded away from zero
when the coefficient of $s$ is changed from $1$ to $t/L\to1$.
Indeed, on $s\ge0$ this change can only decrease the expression, and
on $s\le0$ one may bound it above by $s/2-bh(s)$ for large $m$.
Thus the integral is $O(e^{-cL})$, whereas the factor outside the integral is
$O(L^3)$. We obtain $m q(t,\ldots,t)=o(1)$.

Condition on the selected labels and their columns. Earlier unselected
columns have scores below $t$, which costs at most a factor of two
as in Section~\ref{rare}. The selected scores are at least $t$.
For a regular selection the expected number of blockers is therefore
$o(1)$ by Lemma~\ref{normal}. This proves the matching upper bound,
and hence $D/L\to\cm$ in probability.

\subsection*{Why the correction has order \(\log L\)}

To improve this estimate, we will choose a committee that can leave a
few outsiders unbeaten. Section~\ref{upper} shows how two further
members can cover a small constant times $L$ blockers. Section~\ref{lower}
shows why reducing the committee size by too much makes this impossible.
We need to know when the number of blockers is of order $L$.

For a fixed real $a$, set
\[
 t_a=L-\frac{2\log L+a}{L}.
\]
This choice makes the number of available candidates comparable with
the desired committee size. In fact
\begin{equation}\label{many}
 m\Pr(X_i\ge t_a)\sim\frac{m\phi(t_a)}{t_a}
 \sim\frac{e^a L}{\sqrt{2\pi}} .
\end{equation}
Now suppose $k=\cm L+\Delta$. Look again at \eqref{shift} with $t=t_a$.
Three factors determine its order near the maximum.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Source of the factor & Size of the factor\\
\midrule
Lowering the member score from $L$ to $t_a$ & $e^{(L^2-t_a^2)/2}\sim e^a L^2$\\[2pt]
Width of the interval near the maximum & $L^{-1/2}$\\[2pt]
Adding $\Delta$ members beyond $\cm L$ & $e^{-\Delta\hs}$\\
\bottomrule
\end{tabular}
\end{center}
The product has order $L$ when $\Delta=(\log L)/(2\hs)+O(1)$.
This is the origin of the second term in
$K=\cm L+(\log L)/(2\hs)$.

\paragraph{The integral estimate.}
For integers $k=K+b$ with $b$ in any fixed bounded interval, we claim
\begin{equation}\label{laplace}
 m q(t_a,\ldots,t_a)\sim
 \frac{e^{a-b\hs-\ssx^2/2}}{\sqrt{\cm h''(\ssx)}}\,L .
\end{equation}
Moreover, a fixed fraction of this integral comes from outsiders with
score in
\[
 I=[L-\ssx-L^{-1/2},\,L-\ssx+L^{-1/2}].
\]
In particular, writing $q_I$ for \eqref{q} restricted to that interval,
there is an absolute $c>0$ such that
\begin{equation}\label{window}
 m q_I(t_a,\ldots,t_a)\ge cL e^{a-b\hs}
\end{equation}
for all sufficiently large $m$ depending on $a$ and the bound on $|b|$.

\begin{proof}
Put $f(s)=s-\cm h(s)$. By \eqref{stationary}, $f$ has a unique maximum
at $\ssx$ with $f(\ssx)=f'(\ssx)=0$ and $f''(\ssx)=-\cm h''(\ssx)<0$.
The exponent inside \eqref{shift} equals
\[
 Lf(s)-s^2/2+(t_a-L)s
       -\left(\frac{\log L}{2\hs}+b\right) h(s).
\]
On $|s-\ssx|\le L^{-2/5}$, put $y=\sqrt L(s-\ssx)$. Taylor expansion
gives, uniformly for $|y|\le L^{1/10}$,
\begin{align*}
 Lf(s)&=-\tfrac12\cm h''(\ssx)y^2+o(1),\\
 -s^2/2+(t_a-L)s&=-\ssx^2/2+o(1),\\
 -\left(\frac{\log L}{2\hs}+b\right)h(s)
 &=-\tfrac12\log L-b\hs+o(1).
\end{align*}
The first error is $O(L|s-\ssx|^3)=O(L^{-1/5})$. In the last line the
variation of $h$ costs $O(L^{-2/5}\log L)$. Since $\dd s=\dd y/\sqrt L$,
the contribution to the integral inside \eqref{shift} is asymptotic to
\[
 \frac{e^{-\ssx^2/2-b\hs}}{L}
 \int_\R e^{-\cm h''(\ssx)y^2/2}\dd y .
\]
Outside this neighborhood, strict concavity and the local quadratic
bound give $Lf(s)\le-c'L^{1/5}$. The term involving
$(\log L)/(2\hs)+b$ is nonpositive for large $m$, and
$e^{-s^2/2+(t_a-L)s}$ has bounded integral. Thus the omitted contribution
is $o(1/L)$. Evaluating the Gaussian integral and restoring the factor
$e^{(L^2-t_a^2)/2}/\sqrt{2\pi}$ proves \eqref{laplace}.

Finally, in these coordinates the outsider's score is
$z=t_a-\ssx-y/\sqrt L$. As $\sqrt L(t_a-L)\to0$, the interval
$|y|\le1/2$ lies inside the restriction $z\in I$ for large $m$.
Integrating on this interval instead of the whole real line retains
a fixed positive fraction of the Gaussian integral. This proves
\eqref{window}.
\end{proof}

\paragraph{What the estimate tells us.}
Adding just one member multiplies the prediction in \eqref{laplace}
by a factor approaching $e^{-\hs}$, about $0.092$. The number of
blockers is still of order $L$ after any fixed number of additions,
but we can make its coefficient as small as we like. This distinction
guides the construction. First use individual scores to leave only a
small group of blockers. Then choose the last members specifically for
their performance against that group.

There is one difficulty with the second step. A candidate who has
already been tested against the committee need not behave like a fresh
draw when we ask whether that candidate beats the remaining blockers.
The next section arranges two searches so that each has an independent
pool available for its own list of opponents.

\clearpage
\section{Constructing a committee from the ballots}\label{upper}

The algorithm first selects candidates with high Borda scores.
It then searches for at most two more candidates who, between them,
defeat every remaining blocker. We give the procedure before explaining
why these two searches succeed.

\subsection*{The algorithm}

Fix any order of the labels and partition them in advance into three
pools $A,B,C$ of nearly equal size. The normalized Borda score of
candidate $i$ is
\[
 B_i=\sqrt{\frac{12}{n}}\sum_{v=1}^n
 \left(\frac{\#\{\text{candidates ranked below }i\text{ by voter }v\}}{m-1}
       -\frac12\right).
\]
Make a list of the candidates in $A$ for whom $B_i\ge t_3$, where
$t_3=L-(2\log L+3)/L$. This cutoff will give us enough
candidates in $A$ with high probability. Keep them in the fixed label order. Try
successively longer prefixes $S$ of this list.

\begin{enumerate}
\item From the pairwise vote counts find all blockers of $S$. Separate
them into the blockers in $A\cup B$ and the blockers in $C$.
\item For each nonempty group, search for one candidate who strictly
defeats everyone in that group. Use the following pools.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Blockers to defeat & Pool to search\\
\midrule
Those in $A\cup B$ & $C$\\
Those in $C$ & $B$\\
\bottomrule
\end{tabular}
\end{center}
\item If all required searches succeed, add the candidates found to
$S$ and stop. Otherwise try the next prefix.
\end{enumerate}

If all prefixes fail, return the whole field. The output always
dominates. In a successful search every outsider either lost to a member
of $S$ already or was among the blockers just covered. Counting all
pairwise votes takes $O(nm^2)$ time. Each prefix can be tested using $O(m^2)$
entries of the pairwise vote table. All prefixes together take $O(m^3)$
additional time.

\paragraph{An example of the two searches.}
Suppose a prefix $S$ leaves exactly three blockers, $a\in A$, $b\in B$
and $c\in C$. We look in $C$ for a candidate $u$ who defeats both
$a$ and $b$, and in $B$ for a candidate $v$ who defeats $c$.
If we find both, $S\cup\{u,v\}$ dominates. The search imposes no
other requirements on $u$ or $v$. If, say, $a$ and $b$
have no common defeater in $C$, the algorithm extends the prefix by
one and recomputes the blockers.

\clearpage
\subsection*{Why at most two extra members suffice}

We first analyze an auxiliary procedure in which the initial list uses
$X_i$ in place of $B_i$. The advantage is that this list depends only
on the columns in $A$. At the end we show that the two lists coincide
with high probability.

\paragraph{Step 1. Find a prefix with few blockers.}
Fix $\theta>0$ so small that $\theta h(1)<1/4$ and $\theta<1$.
Consider the single prefix of length
\[
 k=\lceil K+M_+\rceil
\]
for a sufficiently large, fixed $M_+$. The algorithm need not know
$M_+$. Success for this prefix guarantees that the algorithm stops
at this length or earlier. By \eqref{many}, the expected number of
eligible candidates in $A$ is asymptotic to
$e^3L/(3\sqrt{2\pi})$, which exceeds $2k$ for large $m$.
A binomial concentration bound thus gives the required prefix
with high probability.

Condition on its labels and columns. As in Section~\ref{rare}, skipped
labels before the end of the prefix in $A$ have only been conditioned
to have scores below $t_3$. The others are untouched. All these columns
are conditionally independent. For a regular prefix the conditional
mean number of blockers is at most
\[
 2m\bigl(q(t_3,\ldots,t_3)+m^{-7/5}\bigr).
\]
By \eqref{laplace}, the first term divided by $L$ is bounded by a
constant times $e^{-M_+\hs}$. Choose $M_+$ so that the mean is at most
$\theta L/2$ for large $m$. A Chernoff bound gives at most $\theta L$
blockers with high probability. Irregular prefixes have negligible
probability by \eqref{regular}.

\paragraph{Step 2. Beat one group of blockers with one candidate.}
Consider only the blockers in $A\cup B$. Their identities and columns
can be determined from $A\cup B$ alone. No column in $C$ has been
examined. This is the reason for splitting the field into three pools.

Fix the columns in $A\cup B$. Suppose their group of blockers is regular,
has size $1\le r\le\theta L$, and has all scores at most $L$.
A fresh candidate from $C$ must beat these $r$ opponents simultaneously.
Apply the strict version of Lemma~\ref{normal} with the blockers
themselves as the committee. The desired probability is at least
\begin{align*}
 \int_{L-1}^{L-1/2}\phi(z)\Ga(1)^r\dd z-m^{-7/5}
 &\ge \tfrac12\phi(L-1/2)e^{-\theta L h(1)}-m^{-7/5}\\
 &\ge m^{-1}\exp(L/5)
\end{align*}
for large $m$. Each comparison contributes at least $\Ga(1)$ because
$z-X_i\ge-1$ throughout the interval. Its length is $1/2$ and the
density is smallest at its right endpoint. The last bound follows from
$m\phi(L-1/2)=e^{L/2-1/8}/\sqrt{2\pi}$ and $\theta h(1)<1/4$.
Since the $|C|$ fresh candidates are independent, the probability of
finding none is at most $\exp(-|C|e^{L/5}/m)=o(1)$.

An empty group requires no search. The excluded cases of too many
blockers, an irregular group or an excessive score have total probability
$o(1)$ by Step 1, \eqref{regular} and \eqref{max}. We used these
bounds only after the estimate for the fresh pool.

\paragraph{Step 3. Cover the other group.}
Repeat the argument for the blockers in $C$, this time conditioning only
on $A\cup C$ and searching $B$. Each search has unconditional failure
probability $o(1)$. Their failure probabilities can be added even though
the searches need not be independent. This proves an upper bound of
$\lceil K+M_+\rceil+2$ on the size returned by the auxiliary procedure
with high probability.

\subsection*{Why the rankings give the same list}

Fix the column of $i$. The $n(m-1)$ indicators that other candidates
rank below $i$ are now independent, and each for voter $v$ has mean
$U_{vi}$. Hence $\E(B_i\mid U_{\cdot i})=X_i$. For $\delta=m^{-1/3}$,
Hoeffding's inequality and a union bound give
\[
 \Pr\bigl(\max_i |B_i-X_i|>\delta\bigr)
 \le 2m\exp\bigl(-(m-1)\delta^2/6\bigr)=o(1).
\]
It remains to check that no candidate falls so close to the cutoff
that this error can change the list. By \eqref{scalar},
\[
 m\Pr(|X_i-t_3|\le\delta)
 \le 2m\delta\phi(t_3-\delta)+O(m/\sqrt n)
 =O(\delta L^2+m/\sqrt n)=o(1).
\]
Here $m\phi(t_3-\delta)=O(L^2)$ since $\delta L\to0$.
With high probability the two lists are therefore identical.
All further comparisons depend only on the ballots, so fixing the
label order for both searches makes the outputs agree.

For finite-precision arithmetic, it is enough to use a rational cutoff
within $1/m$ of $t_3$ and compare it with $B_i$ by checking signs and
squaring. The same proof works with $2\delta$ in the exclusion interval
around $t_3$. Thus the algorithm does not require exact evaluation of
logarithms.

This proves the upper bound in Theorem~\ref{sharp}. To show that the
algorithm also comes within a constant of optimal, it remains to
bound $D$ from below. This requires ruling out \emph{every} smaller
committee, including those chosen with full knowledge of the votes.

\section{Why a smaller committee cannot work}\label{lower}

Choose a positive constant $M_-$ and put
\[
 k=\lfloor K-M_-\rfloor,\qquad
 t_0=L-\frac{2\log L}{L}.
\]
We will show that if $M_-$ is large enough, then with high probability
every $k$-set has a blocker. We can focus on outsiders in the short
score interval
\[
 I=[L-\ssx-L^{-1/2},\,L-\ssx+L^{-1/2}].
\]
Indeed, if all $k$ members had score $t_0$, the estimate \eqref{window}
in Section~\ref{size} would already predict at least
$cL e^{M_-\hs}$ blockers in $I$. By increasing $M_-$ we can make this
an arbitrarily large constant times $L$.

Why does this help? There are typically only $O(L)$ candidates scoring
at least $t_0$, hence only $\exp(O(L))$ subsets of these candidates.
A probability of failure exponentially small in $L$ could cover them all.
But allowing members with lower scores gives us many more choices.
In fact, a single unrestricted seat could be filled in nearly
$m=\exp(L^2/2)$ ways.

We will see that a modest drop in score increases the number of blockers
fast enough to compensate for the extra choices. For a member far below
$t_0$, a different argument is needed. Imagine removing this member.
We will set aside only candidates scoring at most $L-20$, whereas
every blocker in $I$ scores above $L-2$ for large $m$. Thus none of
the removed candidates can itself be one of these blockers. To restore
domination, a single removed member must beat \emph{every} blocker of
the remaining committee in $I$. Even if we remove several members, one of
them must beat at least its share of these blockers. We will bound the
probability of finding even one such candidate.

\subsection*{How many sets have scores close to $t_0$?}

Write $d_i=L-X_i$ and $d_0=L-t_0=2\log L/L$. Thus $(d_i-d_0)_+$ is
the amount by which candidate $i$ falls short of $t_0$, and $(d_0-d_i)_+$
is the amount by which the candidate exceeds it.

First we check that even the best committee can gain only a bounded
total amount above $t_0$. With high probability, for an absolute $C_0$,
\begin{equation}\label{global}
 d_i\ge0\quad\text{for all }i,\qquad
 \sum_{i=1}^m(d_0-d_i)_+\le C_0 .
\end{equation}
The first assertion is \eqref{max}. For the second, cap each excess at
$d_0$. The sum of the means of the capped variables is
\[
 m\int_{t_0}^L\Pr(X_i>x)\dd x
 \le m\int_{t_0}^L\frac{\phi(x)}{x}\dd x+O(md_0/\sqrt n)
 \le \frac{m\phi(t_0)}{t_0^2}+o(1)=O(1).
\]
Here we used the scalar normal approximation and Mills' inequality,
first at $x$ and then at $t_0$. By independence the variance of the sum
is at most $d_0$ times its mean, hence tends to zero. Chebyshev's
inequality now gives a fixed upper bound with high probability.
The cap changes nothing when all $X_i\le L$.

Next let $H\ge0$. We claim that
\begin{equation}\label{count}
 \E\,\#\left\{T\subseteq\{1,\ldots,m\}\,\bigg|\,
          \sum_{i\in T}(d_i-d_0)_+\le H\right\}
 \le \exp(CL+2LH).
\end{equation}
To count all sizes at once, give candidate $i$ weight
$w_i=\exp(-2L(t_0-X_i)_+)$. Every set counted on the left has
product of weights at least $e^{-2LH}$. Summing the products over
\emph{all} subsets gives $\prod_i(1+w_i)$.

For a standard normal in place of $X_i$, the mean weight is
\[
 \Ga(t_0)+\phi(t_0)\int_0^\infty
 e^{-(2L-t_0)y-y^2/2}\dd y
 \le \Ga(t_0)+\frac{\phi(t_0)}{2L-t_0}=O(L/m),
\]
where $y$ measures how far the score falls below $t_0$. The weight
increases from zero to one, so the scalar normal approximation changes
this mean by at most $O(1/\sqrt n)$. Taking expectations in the product
and using independence proves \eqref{count}.

\subsection*{Which members should we set aside?}

For a proposed $k$-set $S$ let
\[
 B=\left\lfloor\sum_{i\in S}\min\bigl((d_i-d_0)_+,1\bigr)\right\rfloor .
\]
We count only the first unit of each shortfall. The reason is that
when a member is already very weak, lowering that score further can
barely help an outsider beat the committee. The first unit, as we
will see below, always gives a definite gain per unit of shortfall.

Put $J=20$ and set aside the $r$ members with $d_i\ge J+B$, and call the
remaining set $T$. Each member set aside contributes one to the sum
defining $B$, so $r\le B$. The cutoff increases with $B$ because a
member set aside may have to beat as little as a $1/B$ fraction of
the blockers. We want even this to be unlikely.

For the retained members each shortfall is at most $J+B$ times its
capped value. Thus
\begin{equation}\label{core}
 \sum_{i\in T}(d_i-d_0)_+\le (J+B)(B+1),\qquad
 r+\sum_{i\in T}\min\bigl((d_i-d_0)_+,1\bigr)\ge B .
\end{equation}
The first bound controls how many sets we must test. The second will
control how many blockers each of them has.

Fix $B$ between $0$ and $k$. We test every regular set $T$ for which
$r=k-|T|$ lies between $0$ and $B$, both inequalities \eqref{core}
hold, and \eqref{global} holds with the indices restricted to $T$.
Call such a set eligible. By \eqref{count} the expected number of
eligible sets for this $B$ is at most
\begin{equation}\label{budget}
 \exp\bigl(C_1L(B+1)^2\bigr).
\end{equation}
When \eqref{global} holds and all sets are regular,
this includes every $T$ we need. Crucially, for any fixed set of labels
we can test eligibility from its own columns alone. We do not check
whether there actually are $r$ other candidates to complete $S$.

\subsection*{How many blockers remain?}

Recall that $B$ measures the total shortfall with each individual
shortfall capped at one, and that $T$ retains $k-r$ of the $k$ members.
Fix an eligible $T$ and expose its columns. Let $q_T$ be the Gaussian
integral \eqref{q} restricted to $I$, and put $\mu_T=mq_T$. With $z=L-s$,
\[
 \mu_T=\frac{1}{\sqrt{2\pi}}\int_{|s-\ssx|\le L^{-1/2}}
 \exp\left\{Ls-s^2/2-\sum_{i\in T}h(s-d_i)\right\}\dd s .
\]
For $T=\varnothing$ the sum in the exponent is zero.

Compare this integrand with the one for $k$ members all scoring $t_0$.
For each retained member the change in the exponent is at least
\[
 h(s-d_0)-h(s-d_i)
 \ge c_2\min((d_i-d_0)_+,1)-C_2(d_0-d_i)_+ .
\]
Indeed, for $0\le d_i\le d_0+1$ the arguments stay in a fixed compact
interval where $h'$ is positive and bounded above and below. For
$d_i>d_0+1$ use monotonicity and the bound at $d_0+1$. Removing a
member altogether adds $h(s-d_0)$ to the exponent, also bounded
below by a positive constant. Summing and using \eqref{core} and
\eqref{global} on $T$ gives
\[
 k h(s-d_0)-\sum_{i\in T}h(s-d_i)\ge c_3 B-C_3 .
\]
This comparison holds throughout the interval of integration.
Apply \eqref{window} with $a=0$ and $-M_--1< b=k-K\le -M_-$ to obtain
\begin{equation}\label{mu}
 \mu_T\ge c_5 L\exp(M_-\hs+c_3 B).
\end{equation}
The constants can be chosen independently of fixed $M_-$ once $m$
is sufficiently large depending on $M_-$.

Given the columns of $T$, each of the $m-|T|$ remaining candidates
independently blocks $T$ in $I$ with probability $q_T+O(m^{-7/5})$
by Lemma~\ref{normal}. For the empty set use the scalar approximation.
The binomial mean is $(1+o(1))\mu_T$ uniformly, since $|T|\le k=O(L)$
and the total additive error is $O(m^{-2/5})$. The probability of
fewer than $\mu_T/2$ such blockers is at most $\exp(-c_6\mu_T)$.

For each fixed $T$ this conditional bound applies whenever $T$ is
eligible. Multiply by the probability of eligibility and sum over
the label sets. By \eqref{budget} and \eqref{mu}, the probability of
any failure is at most
\[
 \sum_{B=0}^k
 \exp\left\{C_1L(B+1)^2-c_6c_5 L e^{M_-\hs+c_3 B}\right\}.
\]
Since $(B+1)^2e^{-c_3 B}$ is bounded, we can choose $M_-$ large
enough that each term is at most $e^{-L}$. The sum tends to zero.
Thus with high probability every eligible $T$ has at least $\mu_T/2$
blockers in $I$. This rules out domination already if $r=0$.

\subsection*{Can the other members beat these blockers?}

Suppose $r\ge1$. Every member set aside has score at most $L-20$,
whereas all the blockers just counted have scores above $L-2$.
Thus each such blocker lies outside $S$. If $S$ dominates, some
member $w$ set aside must beat at least $\mu_T/(2r)$ of them.

To estimate this probability we start afresh with fixed labels $T,w$,
where $w\notin T$. We expose only their columns, checking eligibility
of $T$, regularity of $T\cup\{w\}$ and $d_w\ge J+B$. We leave the
list of blockers unexposed. For each remaining candidate $j$ we can
then test the two requirements together, independently across $j$.

Group the possible scores of $w$ by $u=\lfloor\min(d_w,L)\rfloor$.
The last group includes all scores at or below zero. Since $k<L-J$
for large $m$, we have $J+B\le u\le\lfloor L\rfloor$. By
Lemma~\ref{normal}, the conditional probability of the joint event
\[
 X_j\in I,\qquad j\text{ blocks }T,\qquad w\succ j
\]
is at most
\begin{equation}\label{weak}
 q_T e^{-u^2/10}+m^{-7/5}\le 2q_T e^{-u^2/10}.
\end{equation}
Indeed, the extra comparison introduces the factor
$\Phi(X_w-z)\le\Phi(2-u)\le e^{-u^2/10}$ for $z\in I$.
Capping $u$ at $L$ ensures $e^{-u^2/10}\ge m^{-1/5}$, so
\eqref{mu} lets us absorb the additive error.

The count $Y$ of these joint events has conditional mean at most
$2\mu_T e^{-u^2/10}$. Apply the binomial tail bound
$\Pr(Y\ge t)\le(e\E Y/t)^t$ for $t\ge\E Y$ at $t=\mu_T/(2r)$.
Since $u\ge20+r$ implies $\log(4er)\le u^2/20$, we get
\[
 \Pr\bigl(Y\ge\mu_T/(2r)\mid\text{columns of }T,w\bigr)
 \le (4er\,e^{-u^2/10})^{\mu_T/(2r)}
 \le \exp\left(-\frac{\mu_T u^2}{40r}\right).
\]

It remains to count the choices for $w$. When $u+1<L$ its score
must be at least $L-u-1$, so by the subgaussian bound the expected
number in this group is at most
\[
 m\Pr(X_w\ge L-u-1)\le m e^{-(L-u-1)^2/2}\le e^{(u+1)L}.
\]
For $u+1\ge L$ even $m$ satisfies the last bound. For fixed $T,w$,
the score of $w$ is independent of eligibility of $T$. Hence we may
multiply this count by \eqref{budget} to bound the expected number
of pairs, dropping the additional regularity test for this count only.

Combining the count and the conditional tail bound, using $r\le B$
and \eqref{mu}, gives a total probability at most
\[
 \sum_{B=1}^k\ \sum_{u=J+B}^{\lfloor L\rfloor}
 \exp\left\{C_1L(B+1)^2+(u+1)L
       -\frac{c_5 L e^{M_-\hs+c_3 B}u^2}{40B}\right\}.
\]
To see that one fixed $M_-$ suffices, divide the exponent by $Lu^2$.
The positive terms are bounded since $u\ge J+B$, and
$e^{c_3 B}/B$ has a positive lower bound for $B\ge1$. Increasing
$M_-$ if necessary makes every exponent at most $-L$. There are
only $O(L^2)$ terms.

With high probability, then, every possible $T$ leaves too many
blockers for the members set aside to cover. No $k$-set dominates.
Any smaller dominating set could be enlarged to size $k$, so
$D>K-M_-$ with high probability.

\paragraph{Putting the two bounds together.}
Write $S_{\rm alg}$ for the committee returned by the procedure on
page~\pageref{upper}. Section~\ref{upper} and the lower bound above give,
simultaneously with high probability,
\[
 K-M_- < D\ \le\ |S_{\rm alg}|\ \le\ \lceil K+M_+\rceil+2,
 \qquad K=\cm\sqrt{2\log m}+\frac{\log(2\log m)}{4\hs}.
\]
Thus $D$ lies within a constant of $K$, and the committee constructed
directly from the ballots has at most $M_-+M_++3$ members more than
an optimal one. This proves Theorem~\ref{sharp}.

The contrast with triples can now be stated in terms of the same
random variable. Theorem~\ref{prob} evaluates the lower tail
$\Pr(D\le k)$ for each fixed $k$, including the event $D\le3$ raised
by Pittel. Theorem~\ref{sharp} locates the typical value of $D$.
The mean count of dominating triples reflects a still rarer event,
$D=1$, because that event makes all $\binom{m-1}{2}$ triples containing
the winner dominate.

\clearpage
\appendix
\section{The normal approximation for one outsider}\label{normalproof}

We prove Lemma~\ref{normal}. The purpose of the conditioning in
Section~\ref{short} was to retain independence across outsiders. Here
we work with just one outsider $j$ and show why the remaining dependence
between comparisons is described by one common normal random variable.

\subsection*{Computing the covariances}

Fix the columns of $S$. For thresholds $u,v$ and a fresh uniform
variable $U$, the two indicators of $U>u$ and $U>v$ have covariance
\[
 1-\max(u,v)-(1-u)(1-v)=\min(u,v)-uv.
\]
Independence across voters now gives
\begin{equation}\label{cov}
 C_{i\ell}:=\operatorname{Cov}(Y_i,Y_\ell\mid\text{columns of }S)
 =\frac{12}{n}\sum_{v=1}^n
 \bigl(\min(U_{vi},U_{v\ell})-U_{vi}U_{v\ell}\bigr).
\end{equation}
The formula also holds on the diagonal. For independent uniform
variables $U,V$, we have $\E[U(1-U)]=1/6$ and
$\E\min(U,V)-\E(UV)=1/3-1/4=1/12$. The expected value of
$C_{i\ell}$ over the committee columns is therefore $2$ if $i=\ell$
and $1$ otherwise.

Each entry is an average of $n$ independent bounded random variables.
The probability that a particular entry differs from its mean by more
than $m^{-3/2}$ is at most $2\exp(-cn/m^3)$ by Hoeffding's inequality.
Each entry uses just two candidate labels, regardless of which committee
contains them. A union bound over the $m^2$ ordered pairs proves
\eqref{regular} simultaneously for all committees.

\subsection*{Subtracting the shared score}

Under the same conditioning, $X_j$ has variance one. The identity
\[
 \int_u^1 (t-1/2)\dd t=\tfrac12u(1-u)
\]
gives $\operatorname{Cov}(X_j,Y_i\mid\text{columns of }S)=C_{ii}/2$.
It is therefore natural to subtract the outsider's own score from
each of the comparisons. Set
\[
 R_i=Y_i-X_j,\qquad V=(X_j,(R_i)_{i\in S}),\qquad d=k+1 .
\]
Suppressing the conditioning from the notation, we have
\begin{align*}
 \operatorname{Cov}(X_j,R_i)&=C_{ii}/2-1,\\
 \operatorname{Cov}(R_i,R_\ell)&=C_{i\ell}-C_{ii}/2-C_{\ell\ell}/2+1 .
\end{align*}
At the mean values of the $C_{i\ell}$, these are exactly the covariances
of independent standard normals. For a regular committee the covariance
matrix $\Sigma$ of $V$ consequently satisfies
\[
 \|\Sigma-I_d\|_F=O(d\,m^{-3/2}),
\]
where the Frobenius norm is the square root of the sum of the squared
entries. This norm bounds the operator norm. All eigenvalues of $\Sigma$
thus lie between $1/2$ and $3/2$ for large $m$.

\subsection*{Controlling the approximation error}

There are two errors to bound. First replace the sum over voters by
a normal vector with the same covariance. Then replace this covariance
by the identity.

Write $V=\sum_{v=1}^n V_v$ as the sum of the independent, conditionally
centered voter contributions. Each of the $d$ coordinates of $V_v$
is bounded in absolute value by $C/\sqrt n$. The vectors
$A_v=\Sigma^{-1/2}V_v$ have total covariance $I_d$ and satisfy
$\|A_v\|\le C'\sqrt{d/n}$. By the multivariate Berry--Esseen inequality
of Rai\v{c} \cite[Theorem 1.1]{raic}, the error on any convex Borel set
in replacing $\sum_v A_v$ by a standard normal vector is at most
\[
 (42d^{1/4}+16)\sum_v\E\|A_v\|^3
 =O\left(\frac{d^{7/4}}{\sqrt n}\right).
\]
Undoing the linear transformation gives the same bound for replacing
$V$ by a normal vector with covariance $\Sigma$.

For the second error, rotate to an eigenbasis of $\Sigma$. Denote the
eigenvalues by $\lambda_1,\ldots,\lambda_d$. In these coordinates the
Gaussian coordinates are independent with variances $\lambda_i$.
Let $p_\lambda$ be the density of a centered normal of variance $\lambda$.
Since
\[
 \frac{\partial}{\partial\lambda}p_\lambda(x)
 =\frac{x^2-\lambda}{2\lambda^2}p_\lambda(x),
 \qquad
 \int_\R\left|\frac{\partial}{\partial\lambda}p_\lambda(x)\right|\dd x
 \le\frac{1}{\lambda}\le 2
\]
for $1/2\le\lambda\le3/2$, changing one variance to one has
$L^1$ error at most $2|\lambda-1|$. Changing one coordinate at a time
and integrating out the other densities bounds the total error on
any event by
\[
 2\sum_{i=1}^{d}|\lambda_i-1|
 \le 2\sqrt d\,\|\Sigma-I_d\|_F=O(d^{3/2}m^{-3/2}).
\]
Since $d\le 2L+1$ and $n/m^4\to\infty$, the two errors together are
less than $m^{-7/5}$ for all sufficiently large $m$.

\subsection*{Recovering the integral}

The inequalities $Y_i\ge X_i$ are the linear inequalities
$X_j+R_i\ge X_i$ in the coordinates of $V$. Reversing any of them,
making any strict, or requiring $X_j$ to lie in an interval still
gives a convex set. Thus the bounds just proved apply to every event
in Lemma~\ref{normal}.

Under the standard normal replacement, write $V=(Z,(G_i)_{i\in S})$.
Given $Z=z$, the comparisons involve independent $G_i$ and have
probabilities $\Pr(G_i\ge X_i-z)=\Phi(z-X_i)$. Integration against
$\phi(z)$ gives \eqref{q}. A reversed comparison gives $\Phi(X_i-z)$,
and an interval constraint restricts the integration. This proves the
lemma.

\end{document}